\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={Quantum Direct Sums at the Adversary Bound}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Adv}{\operatorname{Adv}^{\pm}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\bx}{\mathbf{x}}
\newcommand{\cR}{\mathcal R}

\begin{document}
\title[Quantum direct sums at the adversary bound]{Quantum Direct Sums at the Adversary Bound}
\author{Luca Blanchi}
\date{December 22, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
Let $f$ be a fixed nonconstant Boolean function, possibly partial, with general adversary bound $D$. With $kD/2+a\sqrt{k}$ quantum queries, the optimal worst-case probability of computing all $k$ answers tends to $\Phi(2a/D)$ for every $a<0$, where $\Phi$ is the standard normal distribution function. For Hamming thresholds on the full cube this holds for all real $a$. Parity shows that the two sides of the transition can differ. Computing just the XOR of the answers at fixed error in $(0,1/2)$ takes $kD/2+O(k^{1/3})$ queries. We obtain the upper bounds by estimating the delay of a sequence of quantum circuits. For unitary targets we determine the amortized cost and the tradeoffs between degree bounds on separate classes of queries.
\end{abstract}
\maketitle

\section{Recovering all answers and computing their parity}

Van Dam's interrogation algorithm \cite{Dam} recovers a string of $k$ bits with success probability $\Pr[\operatorname{Bin}(k,1/2)\le q]$ using $q$ quantum queries. The transition from failure to success takes place in a window of width $\sqrt{k}$ around $k/2$. Suppose each bit is itself the value of a Boolean function on a separate input. What determines the location and shape of this transition?

Let $X\subseteq\{-1,1\}^n$ be a nonempty promise and $f:X\to\{0,1\}$. A query multiplies the component at address $(a,i)$ by $x_i^a$, where $\bx=(x^1,\ldots,x^k)\in X^k$. An idle address has phase one. All input-independent gates are free. Let $Q_\epsilon$ denote query complexity with worst-case error at most $\epsilon$. Write $f^{(k)}$ for the vector of answers and $f^{\oplus k}$ for their parity.

Write $D=\Adv(f)$ for the general adversary bound, defined in Section~2. Let $S_k(q)$ denote the largest minimum probability of recovering the vector in $q$ queries, and let $\Phi$ be the standard normal distribution function.

\begin{theorem}\label{boolean}
Fix a nonconstant $f$. For $q=kD/2+a\sqrt{k}+o(\sqrt{k})$,
\[
 \liminf_{k\to\infty} S_k(q)\ge\Phi(2a/D).
\]
There is convergence to this value for $a<0$. For a Hamming threshold on the full cube there is convergence for every real $a$. For $0<\epsilon<1$,
\[
 Q_\epsilon(f^{(k)})=kD/2+O_{f,\epsilon}(\sqrt{k}),
\]
with the more precise expansion
\[
 Q_\epsilon(f^{(k)})=kD/2+\tfrac D2\Phi^{-1}(1-\epsilon)\sqrt{k}+o(\sqrt{k})
\]
if $\epsilon>1/2$ or $f$ is a Hamming threshold on the full cube. For $0<\epsilon<1/2$,
\[
 Q_\epsilon(f^{\oplus k})=kD/2+O_{f,\epsilon}(k^{1/3}).
\]
\end{theorem}

For example, the threshold of $j$ ones among $n$ bits has $D=\sqrt{j(n-j+1)}$. In contrast, the parity of two bits has $D=2$ and a single query gives its value exactly \cite{BBCMW}. At $q=k$ the success probability for all answers is already one. Section~2 gives a sufficient condition for the two sides of the window to agree.

The cube-root remainder for XOR is sharp in general. The companion paper \cite{Exponents} proves a positive correction of this order for majority on any fixed odd number of bits at least three, at sufficiently small fixed error. For a single input bit, ordinary parity takes exactly $\lceil k/2\rceil$ queries \cite{BBCMW}.

The key to the upper bounds is to implement the product of $k$ signs $(-1)^{f(x^a)}$ as a phase in $kD+O(k^{1/3})$ queries. The smaller error term matters even for the vector problem. It lets us run oracle interrogation on subsets of nearly $q/D$ inputs without shifting the limiting probability. For XOR we run the two halves of the phase circuit in opposite directions and interfere their outputs.

Lee and Roland \cite{LR} proved a strong direct product theorem and an XOR lemma. In fact their Claims 2.6 and 5.1 already give the parity lower bound with a loss of order $\sqrt{k}$. Set $\delta=(1-2\epsilon)^{2/k}$ and $\gamma=k^{-1/2}$ in Claim 5.1 and apply Claim 2.6 to the parity function. The resulting bound is at least
\[
 \frac{2\log(1-2\epsilon)+k\log(1+2\gamma D)}
 {4\log(1+\gamma)}.
\]
We use a symmetric exponential weight to reduce this loss. The distributional direct product and XOR problems are studied by Ben-David and Ebtehaj \cite{BE}. Here the leading coefficient is for worst-case error on the full product promise.

\subsection{Unitary implementation}
Fix a finite-dimensional Hilbert space $E$ and unitaries $A_x$ on $E$. The target on $E^{\otimes k}$ is $A_{\bx}=\bigotimes_a A_{x^a}$. An implementation is a block $H_{\bx}=J_1^*U_{\bx}J_0$ of a query circuit between fixed isometries, with
$\max_{\bx}\|H_{\bx}-A_{\bx}\|\le\epsilon$. The norm is the operator norm. There is no renormalization, and the phase is part of the target.

A feasible family consists of maps $K_i(x):E\to V_i$ into finite-dimensional spaces satisfying
\begin{equation}\label{gram}
 I-A_x^*A_y=\sum_i(1-x_i y_i)K_i(x)^*K_i(y)
 \qquad(x,y\in X).
\end{equation}
Set $D_A=\inf_K\max_x\|\sum_i K_i(x)^*K_i(x)\|$.

\begin{theorem}\label{unitary}
For every fixed family and $0<\epsilon<1$, the least number of queries implementing $A_{\bx}$ is $kD_A+O_{A,\epsilon}(\sqrt{k})$.
\end{theorem}

Belovs \cite{Bel} studied the adversary bound for unitary implementation. Equation \eqref{gram} is the phase-oracle specialization of the one-way adversary problem of Belovs and Yolcu \cite[Definition 8.8 and Theorem 8.9]{BY}. They identify the closure of the feasible Las Vegas costs, which sum squared query amplitudes. We count calls in a circuit of fixed length.

Our construction starts with the transducer associated to \eqref{gram}, as in \cite{BY,BJY}. We use Low's interpretation of its cost as a group delay \cite[Eq.~(1.13) and Theorem 1.1]{Low}. A common delay is easy to accommodate by translating a clock state. But the delays on different vectors can differ by order $k$. We estimate the delay on the input, use it to translate the clock, then erase the estimate using a different walk on the output. This also lets us choose among several feasible families when different addresses have separate budgets.

\subsection{Separate degree bounds}

Partition the addresses $i$ into $l$ classes by a map $c$. For $v\in[0,\infty)^l$ define
\[
 B_{x,j}(K)=\sum_{c(i)=j}K_i(x)^*K_i(x),\qquad
 D_{A,v}=\inf_K\max_x\left\|\sum_j v_j B_{x,j}(K)\right\|.
\]
We allow zero prices. The class of $(a,i)$ is $c(i)$.

Replace each queried sign by a noncommuting variable $Z_{a,i}$. A block of a circuit gives a polynomial with operator coefficients, contractive on substituting arbitrary contractions of any common matrix size for the variables. Indeed each query then acts by a direct sum of contractions, with the coefficient spaces tensored with the matrix space. We call such a polynomial a contractive lift of its restriction to signs. We require only nonnegative powers. A word has degree in class $j$ equal to the number of its letters in that class.

Let $\cR(A)$ be the closure of the rates $r$ for which contractive lifts approximate $A_{\bx}$ uniformly with error tending to zero and degrees at most $m_j$ in class $j$, where $m_j/k\to r_j$. Unused budget is allowed. These bounds concern the words of the block. They do not prescribe a common sequence of classes in which the circuit must query.

\begin{theorem}\label{region}
For every fixed family and partition,
\[
 \cR(A)=\{r\ge0:v\cdot r\ge D_{A,v}\ \text{for all }v\ge0\}.
\]
For each such $r$ and fixed $\eta>0$, circuit blocks with $m_j\le\lceil k(r_j+\eta)\rceil$ achieve error $O_{A,r,\eta}(1/k)$. Conversely, at any fixed error less than one, every contractive lift satisfies
\[
 v\cdot m\ge kD_{A,v}-O_{A,\epsilon}(\|v\|_1\sqrt{k}).
\]
\end{theorem}

Belovs, Jeffery and Yolcu \cite[Theorem 7.1]{BJY} give separate query counts for implementing a given transducer. Their error estimate need not vanish when both the costs and the budgets grow linearly. Low's analytic clock construction \cite[Theorem 3.9]{Low} uses a scalar time parameter with assigned port delays. Here we retain a separate clock coordinate for each class. The construction may depend on the surplus $\eta$. For a single class we obtain the sharper budget of Theorem~\ref{unitary} directly.

\section{Lower bounds}

We give the argument for arbitrary prices. Write $\Delta_i(x,y)=1[x_i\ne y_i]$ and $X_i=\operatorname{diag}(x_i I_E)_{x\in X}$. The symbol $\circ$ denotes entrywise multiplication on the input labels, retaining the operator blocks.

\begin{lemma}\label{dual}
Let $\rho=\bigoplus_x\rho_x\ge0$ have trace one and define
\[
 G_0(x,y)=\sqrt{\rho_x}\sqrt{\rho_y},\qquad
 G_1(x,y)=\sqrt{\rho_x} A_x^* A_y\sqrt{\rho_y}.
\]
Then $2D_{A,v}$ is the maximum of $\tr T(G_0-G_1)$ over $\rho$ and Hermitian $T$ with zero diagonal blocks and $\|\Delta_i\circ T\|\le v_{c(i)}$.
\end{lemma}
\begin{proof}
Use positive semidefinite Gram matrices $M_i(x,y)=K_i(x)^*K_i(y)$. The primal minimizes $t$ subject to
\[
 \sum_i 2\Delta_i\circ M_i=C,\qquad
 \sum_i v_{c(i)}M_i(x,x)\le tI,\qquad C(x,y)=I-A_x^*A_y.
\]
To get strict feasibility assign each off-diagonal pair of blocks of $C/2$ to one separating index, then take large diagonal blocks and still larger $t$. For positive prices the minimum is attained since bounded diagonal blocks bound all blocks.

The multiplier $\Gamma$ for the equality gives dual objective $\tr\Gamma C$. Minimizing the Lagrangian in $t$ and the $M_i$ imposes $\tr\rho=1$ and $2\Delta_i\circ\Gamma\le v_{c(i)}\rho$, with $\rho$ the block diagonal multiplier for the inequalities. Conjugation by $X_i$ gives the opposite bound. Thus each filtered matrix annihilates $\ker\rho$, even for zero prices. Every pair of distinct inputs is separated, so after deleting the diagonal blocks we can write $2\Gamma=\sqrt\rho T\sqrt\rho$ by inverting on the support. The two bounds give exactly the asserted norm constraints there, and we extend $T$ by zero. The converse substitution is immediate. Strong duality gives the formula.
\end{proof}

For the sign target $A_x=(-1)^{f(x)}$ write $F=\operatorname{diag}(A_x)$. Replacing $T$ by $(T-FTF)/2$ preserves the objective and contracts every filtered matrix. Write $D_v$ for $D_{A,v}$ in this case. It is the largest norm of a Hermitian $T$ supported on pairs with different answers and satisfying the filter constraints. Indeed such a matrix has symmetric spectrum, and diagonal phases make a top eigenvector $u$ nonnegative. Taking $\rho_x=u_x^2$ gives $G_0=uu^*$ and $G_1=Fuu^*F$, supported on eigenvalues $D_v$ and $-D_v$ for an optimum. With unit prices this is the usual $\Adv(f)$.

\subsection{A weighted norm estimate}
Normalize $\sum_j v_j=1$. Then $\|T\|\le |X|$ since each off-diagonal block has norm at most one. For $s\in(0,1]$ set $W=e^{-sT}$ and $b_j=\exp((s+C_0s^3)v_j)$ for a sufficiently large constant depending only on $X$. We have
\begin{equation}\label{step}
 \|W^{-1/2} X_i W^{1/2}\|\le b_{c(i)}.
\end{equation}
Indeed, putting $Y=T-X_iTX_i=2\Delta_i\circ T$, the product with the adjoint is
\[
 e^{sT/2}e^{-s(T-Y)}e^{sT/2}= e^{sY}+O_X(s^3\|Y\|).
\]
The two expansions agree through degree two, and at $Y=0$ they agree identically. The remainder bound follows by differentiating the third-order Taylor remainder along the segment from $0$ to $Y$ on a bounded set. Now $\|Y\|\le 2v_{c(i)}$.

Let $V$ be a row of operator blocks indexed by $\bx$, each block mapping $E^{\otimes k}$ to a common space. Write $W_k=W^{\otimes k}$ and $\|\cdot\|_2$ for the Hilbert--Schmidt norm. Let $P$ be a contractive lift with degree bounds $m$, and put $H(\bx)=P(\bx)V(\bx)$.

\begin{lemma}\label{box}
$\|H W_k^{1/2}\|_2\le\exp((s+C_0s^3)v\cdot m)\|V W_k^{1/2}\|_2$.
\end{lemma}
\begin{proof}
Before weighting, a letter acts by right multiplication by $X_i^{(a)}$, the sign on copy $a$. After weighting, it acts by right multiplication by $W_k^{-1/2}X_i^{(a)}W_k^{1/2}$. These matrices commute with one another, being simultaneous similarities of commuting signs. On vectorizing the row one uses their transposes. Only one tensor factor changes, so division by $b_{c(i)}$ gives contractions by \eqref{step}.

Evaluate $P$ on these normalized letters multiplied by $z_{c(i)}$, and apply it to the vectorization of $V W_k^{1/2}$. The resulting vector polynomial $Q(z)$ has norm at most $\|V W_k^{1/2}\|_2$ on the unit torus. The same holds for the polynomial
$z^m Q(z_1^{-1},\ldots,z_l^{-1})$. Apply the maximum principle in each variable and evaluate at $z_j=1/b_j$. This bounds $\|Q(b)\|$, as required.
\end{proof}

Take $V(\bx)=\bigotimes_a\sqrt{\rho_{x^a}}$ and $U(\bx)=A_{\bx}V(\bx)$. Their Grams are $G_0^{\otimes k}$ and $G_1^{\otimes k}$. Implementation error $\epsilon$ implies $\operatorname{Re}\tr U^*H\ge 1-\epsilon$. Pairing $UW_k^{-1/2}$ with $HW_k^{1/2}$ and applying Lemma~\ref{box} gives
\begin{equation}\label{pair}
 (1-\epsilon)^2\le e^{2(s+C_0s^3)v\cdot m}
 \left(\tr(WG_0)\tr(W^{-1}G_1)\right)^k.
\end{equation}
The logarithm of the parenthesis is $-2sD_{A,v}+O_X(s^2)$ uniformly by Lemma~\ref{dual}. We can assume $v\cdot m\le kD_{A,v}$, where $D_{A,v}\le D_A$. Taking $s=k^{-1/2}$ proves both implementation lower bounds.

For signs the parenthesis is exactly $e^{-2sD_v}$. A decision circuit using $q$ queries, followed by the phase of its answer and the inverse circuit, gives a block of error at most $2\epsilon$ for the parity phase in $2q$ queries. Taking one class and $s=k^{-1/3}$ in \eqref{pair} proves the parity lower bound.

\subsection{Recovering every answer}
For this task allow a column-valued contractive lift as in Section~1, evaluated on signs, with an answer register and arbitrary workspace. The squared norm in the correct answer subspace is the success probability, with any norm deficit counted as failure. Ordinary query circuits give such columns.

\begin{lemma}\label{alllower}
For $D_v>0$ and $v\cdot m\le kD_v/2$, the minimum success probability of recovering all answers is at most
\[
 \exp\left(-c_f(kD_v-2v\cdot m)^2/k\right)
\]
for normalized prices and some $c_f>0$.
\end{lemma}
\begin{proof}
Use the sign witness and $V=u^{\otimes k}$ viewed as a row. In the vectorized space project onto agreement of the answer and the input labels. For each answer string the projection on the labels is a tensor product of projections $P_b$ onto $f^{-1}(b)$. As odd powers of $T$ have zero compression to either cell,
\[
 \|P_b e^{sT}P_b\|\le\cosh(sD_v).
\]
Consequently removing the weight $W_k^{1/2}$ and then projecting onto agreement costs at most $\cosh(sD_v)^{k/2}$ in norm, by multiplying this map by its adjoint. Transposing the label matrices does not change the estimate. Lemma~\ref{box} bounds the average success for the product distribution with marginal $u_x^2$ by
\[
 e^{-skD_v+2(s+C_0s^3)v\cdot m}\cosh(sD_v)^k .
\]
Choose $s$ a sufficiently small constant times $(kD_v-2v\cdot m)/k$, using continuity for zero gap.
\end{proof}

For ordinary queries this argument is also a specialization of the Alberti adversary method of Ben-David and Ebtehaj \cite[Section 9]{BE}. The witness $\cosh(sD)e^{-sT}$ dominates each cell projection by the compression estimate above. Their Proposition 9.5 and Theorem 9.6 then give the same bound using \eqref{step}. We gave the proof to include the separate degree bounds.

\subsection{The transition window}
Fix a nonconstant $f$ and an optimal sign witness $T$ at unit prices. Set $D=\|T\|$ and $d=\min\{|\lambda|:\lambda\in\operatorname{spec}T\}$. Call $T$ oriented if, for every $i$, at most one of the two rectangles
\[
 T[\{f=0,x_i=b\},\{f=1,x_i=-b\}],\qquad b\in\{-1,1\},
\]
has norm one.

\begin{proposition}\label{profile}
If $q=kD/2+a\sqrt{k}+o(\sqrt{k})$, then
\[
 \limsup_{k\to\infty} S_k(q)\le \Phi(2a/D)
 \quad\text{if } a<0 \text{ or } T\text{ is oriented}.
\]
For $a\ge0$ and $d>0$ we also have $\limsup_k S_k(q)\le\Phi(2a/d)$.
\end{proposition}
\begin{proof}
Put $R=T-\delta(D^2I-T^2)$, where $\delta=k^{-1/3}$ for an oriented witness and $\delta=0$ otherwise. We claim
\[
 \|\Delta_i\circ R\|\le 1+O(\delta^2).
\]
For $\delta=0$ this is immediate. Otherwise, if $\Delta_i\circ T$ has eigenvalue one, its top eigenspace is supported on the two index sets of the unique norm-one rectangle. The perturbation vanishes on compression to their union, since it connects only equal answers with different $i$th bits. For a unit vector at distance $t$ from the eigenspace, the Rayleigh quotient is thus at most $1-ct^2+O(\delta t)$ by the fixed spectral gap. If the norm is strictly below one there is slack. Conjugation by $X_i$ negates the filtered matrix.

Let $R_\Sigma$ be the sum of the $k$ copies of $R$ on the input labels, using transposes on vectorization as before. The initial label vector $u^{\otimes k}$ has eigenvalue $kD$. In the notation of Lemma~\ref{alllower}, the final vector $H$ satisfies
\[
 \|e^{-sR_\Sigma/2}H\|^2
 \le \exp\{-skD+2q(s+O(s\delta^2+s^3))\}
\]
by \eqref{step} and Lemma~\ref{box}, which use only bounded norm and the filter estimates. Taking $s=k^{-1/3}$ shows that $H$ has norm $o(1)$ below the spectral cutoff $h=kD-2q-k^{1/3}\log k$. Indeed its squared norm there is at most $\exp(-\log k+O(1))$. Hence average success is at most
\[
 \max_{b\in\{0,1\}^k}
 \|P_b\mathbf{1}_{[h,\infty)}(R_\Sigma)P_b\|+o(1),
 \qquad P_b=\bigotimes_j P_{b_j},
\]
by squaring the norm of the product of the agreement and spectral projections.

Each cell projection commutes with $|T|$. On a positive eigenspace of $|T|$ of eigenvalue $\lambda$, the two sign projections $(I\pm T/\lambda)/2$ both compress to half the identity on the cell. Thus the displayed maximum is bounded by the largest probability
\[
 \Pr\left[\sum_{j=1}^k \lambda_j\xi_j\ge
 h+\delta\sum_{j=1}^k(D^2-\lambda_j^2)\right]
\]
over $\lambda_j\in\operatorname{spec}|T|$, for independent fair signs $\xi_j$. Zero eigenvalues contribute deterministically.

Choose maximizing eigenvalues for each $k$. Along a subsequence realizing the upper limit of these probabilities, pass to a further subsequence on which $k^{-1}\sum_j\lambda_j^2\to\sigma^2$. For oriented $T$ and $\sigma<D$, the shift divided by $\sqrt{k}$ tends to infinity, so Chebyshev's inequality gives limit zero. Otherwise for $\sigma>0$ the central limit theorem for bounded independent summands gives upper limit $\Phi(2a/\sigma)$ upon dropping the nonnegative shift. If $\sigma=0$ and $a<0$, Chebyshev's inequality again gives zero. Now use $d\le\sigma\le D$.
\end{proof}

All Hamming thresholds $1[|x|\ge j]$ on the full cube, $1\le j\le n$, admit oriented witnesses. Identify inputs with subsets. The incidence matrix between levels $j-1$ and $j$, together with its transpose, has norm $\sqrt{j(n-j+1)}$ by biregularity and each filter is a matching. This attains the adversary bound by \cite[Theorem A.2]{Reichardt} with lower endpoint zero and upper endpoint $j-1$, after complementing the answer. Each matching connects sets missing $i$ to sets containing it, so only one rectangle is used.

Parity on $n$ bits shows why the two sides of the window differ. The cube adjacency matrix has eigenvalues $n-2j$ and matching filters. It is optimal since each bit phase costs one query and their product implements the sign. Below the center, van Dam's procedure on subsets of at most $\lfloor q/n\rfloor$ copies achieves the limit $\Phi(2a/n)$. For odd $n$ we have $d=1$. Computing the parity of the first $n-1$ bits of each copy exactly in $(n-1)/2$ queries and applying oracle interrogation to the remaining bits attains $\Phi(2a)$ for $a\ge0$. For even $n$ all answers are available exactly at $q=kn/2$.

\section{From a feasible family to a circuit}

We first build a circuit with a prescribed delay. In the scalar case a real orthogonal extension makes the phase linear up to a cubic error. This gives Theorem~\ref{boolean} before we turn to the operator estimates needed for Theorems~\ref{unitary} and~\ref{region}.

\subsection{The transfer function}
Write $K_x$ for the column of the $K_i(x)$, $Z_x=\bigoplus_i x_i I_{V_i}$ and $Z(w)=\bigoplus_i w_{c(i)}I_{V_i}$. Equality of Grams in \eqref{gram} makes
\[
 (h,Z_x K_xh)\longmapsto(A_xh,K_xh)
\]
an isometry on the span of these vectors over all $x,h$. Extend by zero on the orthogonal complement to obtain a partial isometry
$U=\left(\begin{smallmatrix}a&b\\ c_0&d\end{smallmatrix}\right)$.
The first summand is the public space $E$, the second the private memory. Put
\[
 V_x(w)=(I-d Z(w)Z_x)^{-1}c_0,\qquad
 P_x(w)=a+b Z(w) Z_x V_x(w).
\]
In the open polydisc the inverse exists, and $P_x$ is contractive because $U$ takes $(h,Z(w)Z_xV_x(w)h)$ to $(P_x(w)h,V_x(w)h)$.

Suppose first that $I-dZ_x$ is invertible for every $x$. Then $V_x(\mathbf1)=K_x$. Pairing the preceding identity with the defining isometry gives
\[
 A_x^*P_x(w)=I+K_x^*(Z(w)-I)V_x(w).
\]
For $\theta\in[-\pi,\pi]^l$ we obtain, in any fixed order,
\begin{equation}\label{delay}
 P_x(e^{i\theta})=A_x e^{i\theta_l B_{x,l}}\cdots e^{i\theta_1 B_{x,1}}
       +O_K(\|\theta\|^2).
\end{equation}
Only the linear terms have to agree. The expansion holds near zero by analyticity. Elsewhere contractivity suffices, taking radial limits off the zero set of the denominator, a null set since its constant term is one.

There are two ways to deal with a singular inverse.

\begin{lemma}\label{regular}
In one class, \eqref{delay} holds with some $0\le B_{x,1}\le K_x^*K_x$. In any number of classes we can ensure invertibility by increasing every $K_i(x)^*K_i(x)$ by $\delta I$ for arbitrarily small $\delta>0$.
\end{lemma}
\begin{proof}
For one class let $M=\ker(I-dZ_x)$. It reduces the contraction $dZ_x$, since a fixed vector is fixed by the adjoint too. For $v\in M$, contractivity forces $U(0,Z_xv)=(0,v)$, so $(0,Z_xv)$ lies in the initial space. Hence $K_x$ can be replaced in the defining pair at $x$ by $K'_x=(I-\Pi_M)K_x$. Since $c_0=(I-dZ_x)K_x$, the resolvent applied to $c_0$ can be computed on $M^\perp$. The same pairing gives \eqref{delay} with $B_{x,1}=(K'_x)^*K'_x$.

For several classes append $\sqrt\delta I$ in a fresh orthogonal summand for each $(i,x)$. This preserves \eqref{gram}. Use the enlarged maps in the construction of $U$. If $dZ_xv=v$, write $(0,Z_xv)$ as a sum of defining vectors $(h_y,Z_yK_yh_y)$. Comparing the private components before and after applying $U$ gives
\[
 \sum_y (Z_y-Z_x)K_yh_y=0,\qquad \sum_y h_y=0.
\]
For each $y\ne x$ an added summand at a separating index forces $h_y=0$. Thus $h_x=0$ and $v=0$.
\end{proof}

\subsection{The clock}
For a length $L$ use the unit vector
\[
 u_t=\sqrt{2/(L+1)}\sin(\pi(t+1)/(L+1)),\quad 0\le t<L,
\]
extended by zero. Let $\theta$ have law $|\sum_t u_t e^{it\theta}|^2\,d\theta/(2\pi)$ on $[-\pi,\pi]$ and set $\Phi_L(b)=\mathbb E e^{ib\theta}$. By Parseval,
\[
 \mathbb E|1-e^{i\theta}|^2=\sum_t|u_t-u_{t-1}|^2
 =2-2\cos(\pi/(L+1)).
\]
The last equality follows from the sine recurrence. Thus $\mathbb E\theta^2=O(L^{-2})$ and, by symmetry,
\begin{equation}\label{window}
 -1\le\Phi_L(b)\le1,\qquad 0\le1-\Phi_L(b)\le C b^2/L^2 .
\end{equation}

Write $B_j=\sum_{a=1}^k B_{x^a,j}^{(a)}$, where the superscript means action on that factor alone. We suppress the dependence on $\bx$.

\begin{lemma}\label{packet}
For any nonnegative integer vector $m$, a circuit block $H_m$ of degrees at most $m_j+L-1$ satisfies
\[
 \left\|H_m-A_{\bx}\Phi_L(B_l-m_l)\cdots\Phi_L(B_1-m_1)\right\|
 \le C_K k/L^2 .
\]
For $m_j\le N_j$ all these blocks can be selected coherently in $\sum_j(N_j+L-1)$ queries.
\end{lemma}
\begin{proof}
For each factor use a separate memory, tensored with the other public factors. The memories form a direct sum. At a clock position $\alpha\in\mathbb N^l$ pass the public vector successively through the $k$ copies of $U$, each acting on the public space and its own memory. Route the outgoing memory at address $i$ to position $\alpha+e_{c(i)}$ with the corresponding sign. One query suffices for all memories and all positions of the same total degree. Other registers use the idle address.

For one factor, if $s$ and $p$ are the generating series of the incoming public and outgoing private vectors, then $p=c_0s+d Z(w)Z_xp$. The public output series is $P_x(w)s$. Hence the cascade has transfer function $\bigotimes_a P_{x^a}(w)$. Start the public input in clock state $u^{\otimes l}$ and compress the public output against its translate by $m$. Only positions in the rectangle from zero to $(N_j+L-1)_j$ are needed. Positions are processed in order of total degree, with no query before position zero. Projections discarding overflow and the contractions $U$ can all be dilated with fresh failure spaces kept apart from the output. Each successful path from $\alpha$ to $\beta$ uses exactly $\beta_j-\alpha_j$ letters of class $j$. Selection of the translate changes only the final compression.

Coefficient extraction therefore gives, with independent clock angles,
\[
 H_m=\mathbb E\left[e^{-i m\cdot\theta}
       \bigotimes_a P_{x^a}(e^{i\theta})\right].
\]
One may first integrate at radii less than one and use dominated convergence. Telescoping \eqref{delay} costs $O_K(k\|\theta\|^2)$. Operators on distinct copies commute, so like classes can be grouped while keeping the order on each copy. Integrating in that order proves the estimate.
\end{proof}

\section{Boolean phases and oracle interrogation}

\begin{lemma}\label{cubic}
For $A_x=(-1)^{f(x)}$ and every fixed $\delta>0$, a circuit block implements
$A_{\bx}$ to error $\delta$ in $kD+O_{f,\delta}(k^{1/3})$ queries.
\end{lemma}
\begin{proof}
Assume $D>0$, the constant case being immediate. Take real optimal Gram matrices in \eqref{gram}, by averaging with their conjugates. Extend the defining isometry to a real orthogonal matrix on the full space. As in Lemma~\ref{regular}, remove the fixed space of $dZ_x$ when evaluating the resolvent at one. This argument still applies since any fixed vector $v$ satisfies $U(0,Z_xv)=(0,v)$ by norm preservation. Thus $P_x(1)=A_x$ and $P'_x(1)=A_x d_x$ with $0\le d_x\le D$.

For $w$ on the unit circle near one, norm preservation in the transfer identity gives $|P_x(w)|=1$. The argument of $A_x P_x(e^{i\theta})$ vanishing at zero is odd by reality. Consequently
\[
 P_x(e^{i\theta})=A_x e^{i d_x\theta}+O_f(|\theta|^3).
\]
Write $g=\sum_a(D-d_{x^a})$. The block with shift $m$ and width $L$ in Lemma~\ref{packet} now satisfies
\[
 |H_m-A_{\bx}|\le C_f\frac{k^{2/3}+(kD-g-m)^2}{L^2}.
\]
Indeed the error before integration is at most $\min(2,C_f k|\theta|^3)\le C'_f k^{2/3}\theta^2$ by telescoping. Apply \eqref{window} to the remaining exponential.

The larger the deficit $g$, the wider the packet we can afford. Prepare a flag with probability $g/(kD)$ by choosing a uniform slot coherently, reading its fixed number of bits and rotating the flag according to $(D-d_{x^a})/D$. Amplitude estimation \cite[Theorem~12]{BHMT} gives an estimate $\widehat g\in[0,kD]$ with error
\[
 O_f(\sqrt{kg}/M+k/M^2)
\]
with probability at least $8/\pi^2$ in $O_f(M)$ queries. Put $h=k^{1/3}$. Taking $M=\lceil C_{f,\eta}h\rceil$ and the median of a constant number of repetitions, we obtain
$|\widehat g-g|\le\eta(g+h)$ except with probability $\eta$, for any fixed $0<\eta<1/2$. Here $\sqrt{kg}/h=\sqrt{hg}$.

Keep the estimate coherent and choose
\[
 m=\lfloor kD-\widehat g\rfloor,\qquad
 L=\lceil Ch+\widehat g\rceil,\qquad C\ge1 .
\]
Even on a bad estimate $m+L-1\le kD+Ch$, so the controlled circuits can be padded to a common length. On a good estimate $|kD-g-m|\le 1+2\eta(h+\widehat g)$, giving error $O_f(C^{-2}+\eta^2)$. Undo estimation and compress onto the initial ancillas. The block is then the average of the controlled blocks with the readout probabilities, so bad estimates cost at most $2\eta$. Choose $\eta$ small and $C$ large to finish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{boolean}, conclusion]
Use Lemma~\ref{cubic} for $A_x=(-1)^{f(x)}$. For parity take block error $2\epsilon$ and pad the circuit to even length. Prepare two branches with equal amplitudes. Run the first half forward from the input vector on one branch and the second half backwards from the output vector on the other. The branches share one query per step by controlled routing. Measuring the control in the Hadamard basis gives a sign with expectation equal to the real part of the block. The error is at most $\epsilon$.

For all answers put $t=\lfloor q/D-k^{5/12}\rfloor$. For each fixed $\delta>0$ we can implement the phase for $t$ inputs with error $\delta$ in $tD+O_{f,\delta}(t^{1/3})\le q$ queries for large $k$. As in \cite{Dam}, prepare the uniform superposition over subsets $S$ of size at most $t$. Run the phase circuit under subset control. Route its addresses to the members of $S$ in increasing order and fill unused positions with a fixed input from $X$, correcting the known extra signs. The ideal phase is $(-1)^{\sum_{a\in S} f(x^a)}$. The error on the selected block is at most $\delta$ in norm because the subsets label orthogonal branches.

Apply the Walsh--Hadamard transform on the subset register. The ideal amplitude at the correct answer is
$\sqrt{\Pr[\operatorname{Bin}(k,1/2)\le t]}$. The actual amplitude projected onto the designated output ancilla differs by at most $\delta$. By the central limit theorem the ideal probability tends to $\Phi(2a/D)$. Let $\delta$ decrease to zero after taking the lower limit in $k$. Proposition~\ref{profile} proves the matching upper bounds. Monotonicity then gives the quantile formula by bracketing the desired probability between two neighboring values of $a$. In all other cases taking fixed $a$ sufficiently negative and sufficiently positive gives the stated $O(\sqrt{k})$ remainder.
\end{proof}

\section{Operator-valued delays}

The spectrum of $B_j$ can have width proportional to $k$. Moreover the $B_j$ need not commute. We estimate several such sums in succession, retaining all auxiliary registers. The following argument uses the two-reflection walk underlying qubitization \cite{LC}.

\begin{lemma}\label{walk}
Fix finitely many tables $0\le C_{x,b}\le R_b I$ on $E$. Set $C_b=\sum_a C_{x^a,b}^{(a)}$. In $O(\sqrt{k})$ queries there is an isometry $J$ with integer registers $M_b$ in $[0,\lceil kR_b\rceil]$ such that
\begin{equation}\label{rms}
 \|(C_b-M_b)J\|\le C\sqrt{k}\qquad\text{for every }b.
\end{equation}
Here $C_b$ acts on the output public space, and $C$ may depend on the tables. Replacing the tables by $A_x C_{x,b}A_x^*$ gives an isometry $J'$ satisfying $J'A_{\bx}=(A_{\bx}\otimes I)J$.
\end{lemma}
\begin{proof}
Skip zero tables. For a table $b$, let $V$ append a uniform copy index and a zero flag. Controlled by the index $a$, use the Hermitian involution
\[
 S_a=\begin{pmatrix}H_a&\sqrt{I-H_a^2}\\
             \sqrt{I-H_a^2}&-H_a\end{pmatrix},
 \qquad H_a=C_{x^a,b}^{(a)}/R_b .
\]
Read $x^a$ coherently, apply the tabulated gate and undo the read. This costs $2n$ queries, since a bit can be read by interference with the idle address. For $S=\bigoplus_a S_a$ set $W=(2VV^*-I)S$ and $Q=(W+W^*)/2$. Then
\[
 QV=V C_b/(kR_b),\qquad \|[C_d,W^t]\|\le 2tR_d
 \quad(t\ge0)
\]
for every table $d$. Indeed $C_d$ commutes with the reflection about the range of $V$, and in each block of $S$ only one summand can contribute to the commutator.

Prepare a time register with the sine amplitudes of length $q=\lceil\sqrt{k}\rceil$, padded by one zero. Apply $W^t$ controlled by time $t$ and take the inverse Fourier transform of length $q+1$. The powers require at most $q$ controlled walk steps. For eigenphase $\omega$ and Fourier outcome $y$, put $\theta_y=2\pi y/(q+1)$. Orthogonality of the Fourier characters gives
\[
 \mathbb E|e^{i\omega}-e^{i\theta_y}|^2
 =2-2\sum_{t=1}^{q-1}u_tu_{t-1}=O(q^{-2}).
\]
The zero removes the cyclic cross term. By the spectral theorem the difference between $kR_b Q$ and the register $kR_b\cos\theta_y$ on the resulting isometry has norm $O(kR_b/q)$.

The walk may have moved the state out of the range of $V$. However, before the Fourier transform, on the component of time $t$,
\[
 (C_b-kR_b Q)W^t V=[C_b,W^t]V .
\]
This costs at most $2qR_b$ in norm on the whole state. Add the two estimates, clip the register to $[0,kR_b]$ and round to the nearest integer. Clipping cannot increase the residual since $C_b$ commutes with the register and has spectrum in this interval.

Each subsequent estimation uses fresh registers. It commutes with earlier readouts and adds at most $2qR_d$ to the residual for an earlier table $d$, by the same commutator bound. This proves \eqref{rms}. Finally conjugating the tables conjugates each entire $S_a$, including its off-diagonal blocks, by the public target. The other gates of the walk and the Fourier transforms act on auxiliary spaces. The read workspaces return to zero. This proves the claimed intertwining without calling the target.
\end{proof}

\subsection{Compression after estimation}
We record the error estimate that allows a choice between different feasible families. Fix a finite list indexed by $\beta$, each satisfying \eqref{delay}. Apply Lemma~\ref{walk} to all their tables $B_{x,j}^{\beta}$, writing $B_j^\beta$ for the sums. Decompose $J$ into components $J_m$ indexed by the entire list of readouts $m=(m_{\beta,j})$. For every unit vector $h$,
\begin{equation}\label{total}
 \sum_{m,\beta,j}\|(B_j^\beta-m_{\beta,j})J_m h\|^2\le C k .
\end{equation}
All remaining auxiliary spaces are spectators in the following blocks.

Choose an index $\beta=\beta(m)$ from the readouts alone or declare failure. In each successful branch apply Lemma~\ref{packet} for that family with translations $m_{\beta,j}$. On failure use the zero block. Keep clock failure spaces separate from the public and estimation registers. On the designated clock output reverse the circuit for $J'$ and project the estimation ancillas onto their initial state. Write $\mathcal P$ for the controlled clock block and $p$ for the supremum over input strings and unit vectors of $\sum_{m\text{ failed}}\|J_m h\|^2$.

\begin{lemma}\label{compression}
The block $J'^*\mathcal P J$ has error at most $Ck/L^2+p$, with $C$ depending on the fixed list.
\end{lemma}
\begin{proof}
Use $J'^*=A_{\bx}J^*(A_{\bx}^*\otimes I)$ and remove the public target on the left. By Lemma~\ref{packet} the cost of replacing all successful blocks by their ordered products of $F_j=\Phi_L(B_j^\beta-m_{\beta,j})$ is at most $Ck/L^2$, since the blocks form a direct sum. Failed branches contribute a positive deficit of norm at most $p$.

On the successful components write $D_j=I-F_j$, with $D_j=0$ on failures. By \eqref{window} and \eqref{total},
\[
 0\le D_j\le 2I,\qquad
 \|D_j^{1/2}J\|^2\le C k/L^2 .
\]
Indeed the selected squared residuals are a subsum of \eqref{total}. Expand the ordered product of $I-D_j$. After compression a linear term is bounded by the displayed estimate. In every longer product use $\|D_j J\|\le\sqrt2\|D_j^{1/2}J\|$ at the two ends and $\|D_j\|\le2$ in between. The number of terms depends only on $l$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{unitary}, upper bound]
Take an optimal family for one class. By Lemma~\ref{regular} its delay is bounded by $D_A I$. Use $R_1=D_A$ in Lemma~\ref{walk}, so no translation exceeds $\lceil kD_A\rceil$. There is no failure. Taking $L=\lceil C_\epsilon\sqrt{k}\rceil$ in Lemma~\ref{compression} gives the required accuracy for large enough $C_\epsilon$. The clock uses at most $\lceil kD_A\rceil+L-1$ calls, and estimation and its reversal use $O_A(\sqrt{k})$ more. If $D_A=0$ the family is constant by \eqref{gram}.
\end{proof}

\section{Choosing a feasible family}

Suppose $v\cdot r\ge D_{A,v}$ for all $v\ge0$. Rather than bound every $B_{x,j}$ separately, we first average them against a state. Let $\rho$ range over the block diagonal density matrices of Lemma~\ref{dual}, and set
\[
 b_j(\rho,K)=\sum_x\tr(\rho_x B_{x,j}(K)).
\]

\begin{lemma}\label{finite}
For every $\xi>0$ there is a finite list of feasible families with nonsingular inverses at $\mathbf1$ such that for each $\rho$ some member satisfies $b_j(\rho,K)\le r_j+\xi$ for every $j$.
\end{lemma}
\begin{proof}
For fixed $\rho$, the set of vectors $b(\rho,K)$ plus the positive orthant is convex by taking convex combinations of Gram matrices. For every $v\ge0$,
\[
 \inf_K v\cdot b(\rho,K)\le D_{A,v}\le v\cdot r .
\]
Thus $r$ belongs to its closure, since any strictly separating functional bounded below on this set must have nonnegative coefficients. Choose a family within $\xi/3$ of the desired upper bounds. The padding of Lemma~\ref{regular} costs less than another $\xi/3$ per class. By continuity the resulting family works on a neighborhood of $\rho$. Take a finite subcover.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{region}, upper bound]
Take $\xi=\eta/5$. Apply Lemma~\ref{walk} to the list from Lemma~\ref{finite}. For a readout $m$ choose the first $\beta$ satisfying
\[
 m_{\beta,j}\le k(r_j+2\xi)\qquad(1\le j\le l).
\]
Declare failure if there is none. To bound the failure probability fix $\bx$ and a unit vector $h$. For $h_m=J_m h\ne0$, let $\sigma_{m,a}$ be the reduced density matrix of $h_m/\|h_m\|$ on public factor $a$. Form
\[
 \rho_x^m=\frac1k\sum_{a:x^a=x}\sigma_{m,a}.
\]
This is a block diagonal state when assembled over $x$. It is used only in the proof. For every family and class,
\[
 b_j(\rho^m,K^\beta)
 =\frac{\langle h_m,B_j^\beta h_m\rangle}{k\|h_m\|^2}.
\]
On a failed branch the family supplied by Lemma~\ref{finite} violates at least one readout bound. Thus for some $(\beta,j)$,
$\|(B_j^\beta-m_{\beta,j})h_m\|\ge k\xi\|h_m\|$.
Summing \eqref{total} gives $p\le C/(k\xi^2)$.

Take $L=\lfloor k\xi\rfloor$ for sufficiently large $k$. Lemma~\ref{compression} gives error $O(1/k)$. The controlled clocks use a common rectangle with sides at most $\lfloor k(r_j+2\xi)\rfloor+L-1$. Their direct sum uses the maximum degree in each class. Estimation and reversal add $O(\sqrt{k})$ to each degree. We count degrees in the gate sequence, using a forward letter for each query even in the reversed circuit. On signs this implements the inverse because sign queries are self-adjoint. On arbitrary contractions the resulting block is still contractive, whether or not the readout registers return to their initial state. The budgets are at most $\lceil k(r_j+\eta)\rceil$ for large $k$. Letting $\eta$ decrease proves the assertion by closure.
\end{proof}

The subset construction in Section~4 also preserves separate degree bounds. Let $\cR_{\mathrm{all}}(f)$ be defined as in Section~1 for the contractive columns of Lemma~\ref{alllower}, with minimum success tending to one.
\begin{corollary}\label{allregion}
For $A_x=(-1)^{f(x)}$ one has $\cR_{\mathrm{all}}(f)=\tfrac12\cR(A)$.
\end{corollary}
\begin{proof}
Lemma~\ref{alllower} gives all necessary price inequalities. For sufficiency use $t=\min(k,\lceil k/2+k^{2/3}\rceil)$ in the subset construction, so the binomial tail tends to zero. Use Theorem~\ref{region} on the $t$ slots with any fixed positive surplus. Keep only the column compressed onto the designated ancilla. For each subset the substitution replaces letters by letters of the same class or by known signs. It preserves contractivity and cannot increase degrees. Taking the direct sum, preparing the subset state and applying the final transform preserve these properties. Since $t/k\to1/2$, closure gives the result.
\end{proof}

\section{Why one feasible family need not suffice}
Consider the three inputs $X=\{(+,+,+),(-,+,+),(+,-,-)\}$, in this order, with scalar targets $+1,-1,-1$. Put addresses 1 and 2 in the first class and address 3 in the second. Then
\[
 D_{A,v}=\sqrt{v_1^2+\min(v_1,v_2)^2},\qquad
 \cR(A)=\{r\ge0:r_1\ge1,\ r_1+r_2\ge\sqrt2\}.
\]
Indeed, for positive prices write $p=v_1$, $q=\min(v_1,v_2)$ and let $t$ bound the weighted costs. At the positive input let $a$ be the squared norm at address 1 and $b$ the sum at 2 and 3. Cauchy--Schwarz on the two pairs of opposite signs gives $at\ge p$ and $bt\ge q$. Thus $t^2\ge p^2+q^2$. Equality follows by using separate addresses for the two pairs, choosing the cheaper of 2 and 3. For an address of price $w$ use scalar $\sqrt{w/t}$ at the positive input, its reciprocal at the corresponding negative input and zero elsewhere. Zero prices follow by approximation from above, since the cost of each fixed family is continuous. The two inequalities for the region suffice by convexity of $\sqrt{1+s^2}$ on $0\le s\le1$, with $s=v_2/v_1$.

By contrast, a single family with $B_{x,j}\le r_j I$ exists exactly when
\[
 r_1^2\ge 1+\max(1-r_2,0)^2.
\]
In fact the first two squared norms at the positive input must be at least $1/r_1$ and $\max(1-r_2,0)^2/r_1$, respectively, since address 3 contributes at most $r_2$ to the second inner product. These bounds are attained by taking the positive square roots, using $\sqrt{r_1}$ on the corresponding negative inputs and putting $\sqrt{\min(r_2,1)}$ at address 3 on the first and third inputs. All other entries vanish. In particular $(1,\sqrt2-1)$ is attainable asymptotically although a single family with $r_1=1$ requires $r_2\ge1$.

\end{document}